\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdftitle={How Much Initial Information Predicts a Scattering Pulse or a Spin Texture?},pdfauthor={Jiaxu Wen}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Tr}{tr}
\DeclareMathOperator{\sym}{sym}
\DeclareMathOperator{\skewop}{skew}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Span}{span}

\begin{document}

\title{How Much Initial Information Predicts a Scattering Pulse or a Spin Texture?}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.1.0, 31 December 2026}

\begin{abstract}
When does a one-point quasiparticle distribution suffice to predict a macroscopic reading? We determine the least order of exact ensemble records at a prescribed worst-case error in two settings. For unit hard rods loaded by three fixed smooth dimer sources or their mixtures, one or two points always suffice for an unmarked density detector at tolerance $0.1$. No algorithm decides which order is needed on every ray in a computable list of rational observation schedules. A mechanical crossing threshold amplifies any nonzero drift detuning by $\sqrt{n}$ in detector units. The fixed velocity law has effectively summable but unbounded internal levels. We give positive criteria for ordinary mixing sources and Gibbs domains. In the periodic spin-half isotropic Heisenberg chain, a relative-energy estimate compares arbitrary smooth product textures with the classical Schr\"odinger map. The weak spin error at $t=TL^2$ is $O_T(L^{-1/3})$; at $t=\tau L$ the spin change agrees with the initial exchange torque to $O_\tau(L^{-4/3})$. We quantify the effect of initial defects and determine the sharp prediction radius for mixtures on compact smooth texture families.
\end{abstract}

\maketitle

\section{Prediction from equal initial records}
\label{sec:intro}

Generalized hydrodynamics (GHD) describes ballistic transport in integrable many-body systems through a local one-point quasiparticle distribution, while diffusive and dispersive corrections encode collisions, long-range initial correlations, and quantum exchange~\cite{HubnerBiagettiDeNardisDoyon2024,Doyon2025,DeNardisBernardDoyon2018}. Recent microscopic studies have clarified how long-range initial correlations enter diffusive hydrodynamics~\cite{HubnerBiagettiDeNardisDoyon2024} (pp.~1--2, Eqs.~(1)--(5), discussion on p.~4), conditions for vanishing projected hydrodynamic noise~\cite{Doyon2025} (Secs.~3, 4.2, 5, especially Eqs.~(95)--(96), and Sec.~6), and how scattering expressions govern the diffusion matrix~\cite{DeNardisBernardDoyon2018} (pp.~2--3, Eqs.~(3)--(7)). For hard-rod gases specifically, one- and two-point microscopic closures~\cite{HubnerEtAl2025} (Secs.~1.1--1.3, 2.1, 3, and Apps.~A and D), single-sample coarse graining without ensemble averaging~\cite{Hubner2025} (Secs.~2, 3.2--3.4, 4, and 5), and the effect of initial spatial correlations on inhomogeneous displacements~\cite{Kundu2026} (Secs.~2--5 and 7) have been analyzed in detail.

A stationary diffusion coefficient or a closure equation for a given preparation does not, however, answer a basic operational question: given only a specified finite-order initial record of an unknown preparation drawn from a physical class, what is the \emph{least information order} that predicts a specified future macroscopic expectation within a prescribed absolute tolerance $\varepsilon>0$? Vanishing dynamical noise leaves the initial ensemble law and its fluctuation tails to be constrained by preparation data, and a single-sample realization differs fundamentally from exact equality of ensemble $k$-point expectations across distinct candidate preparations.

We formulate this problem uniformly across classical integrable scattering and quantum spin dynamics through the geometry of equal-record fibers. At system scale $n$ (or circumference $L$ in a spin ring), let $\mathcal{C}_n$ be a specified class of initial physical states, let $M_n(\rho)\in\mathbb{R}$ be the expectation of a target macroscopic observable at a prescribed observation time and spatial window, and let $\mathcal{R}_k(\rho)$ denote the exact ensemble order-$k$ initial record. Unless stated otherwise, $k$ counts distinct points of the initial velocity-resolved density, incoming soliton slots, or distinct spin sites (always including all lower orders). Order $k=0$ uses only the known class constraints $\rho\in\mathcal{C}_n$. Sliding-window records and population-only versus transverse spin records are distinguished explicitly.

Because $\mathcal{R}_k(\rho)$ consists of exact ensemble expectations rather than a finite sample, the best worst-case absolute prediction error attainable by any estimator $\widehat{M}$ (linear or nonlinear) at scale $n$ is the minimax radius
\begin{equation}
  r_k(n) = \inf_{\widehat{M}} \sup_{\rho\in\mathcal{C}_n}
  \bigl|M_n(\rho) - \widehat{M}\bigl(\mathcal{R}_k(\rho)\bigr)\bigr|.
  \label{eq:minimax_def}
\end{equation}
For each attainable record value $y$, the fiber $\mathcal{F}_n(y)=\{\rho\in\mathcal{C}_n:\mathcal{R}_k(\rho)=y\}$ carries an intrinsic diameter $\sup_{\rho_1,\rho_2\in\mathcal{F}_n(y)}|M_n(\rho_1)-M_n(\rho_2)|$. Any pair of positive states sharing the record with observable gap $g$ forces worst-case error at least $g/2$, whereas choosing $\widehat{M}(y)$ to be the midpoint of the feasible range on $\mathcal{F}_n(y)$ attains half the maximal fiber diameter:
\begin{equation}
  r_k(n) = \frac{1}{2}
  \sup_{\substack{\rho_1,\rho_2\in\mathcal{C}_n \\
        \mathcal{R}_k(\rho_1)=\mathcal{R}_k(\rho_2)}}
  \bigl|M_n(\rho_1) - M_n(\rho_2)\bigr|.
  \label{eq:fiber_radius}
\end{equation}
For a finite list of target means under maximum loss, one takes the maximum scalar radius. Moreover, if a static approximation $M_n^{\mathrm{stat}}(\rho)$ satisfies $\sup_{\rho\in\mathcal{C}_n}|M_n(\rho)-M_n^{\mathrm{stat}}(\rho)|\le \delta_n$, then applying any estimator for one functional directly to the other shows
\begin{equation}
  \bigl|r_k(n) - r_k^{\mathrm{stat}}(n)\bigr| \le \delta_n.
  \label{eq:stability}
\end{equation}
The asymptotic minimax radius is $r_k = \limsup_{n\to\infty} r_k(n)$ (with the stated normalization), and the least information order at tolerance $\varepsilon>0$ is the smallest $k\ge 0$ with $r_k\le\varepsilon$, tested with strict margins away from $\varepsilon$.

Three physical space-time scales govern this decision. In a scattering train of $n$ possible incoming encounters, a density averaged over distances $O(n)$ at time $t\propto n$ has \emph{Euler resolution}; its first $O(1/n)$ refinement has \emph{gradient resolution}; and a slow pulse and detector of width $L=\sqrt{n}$ at the same encounter time $t\propto n$ have \emph{square-length resolution}, exhibiting an $O(1)$ contrast in a moving frame whose clock and center are fixed identically across competing preparations. In the periodic spin-half XXX chain of circumference $L$ ($h=1/L$), the corresponding clocks are the linear (gradient) time $t=\tau L$, where the leading profile is static and exchange produces an $O(L^{-1})$ torque change, and the square-length (dispersive) time $t=TL^2$, where reversible spin precession produces an $O(1)$ spin rotation.

Two mechanisms determine the radius in our examples (Fig.~\ref{fig:signals}).

\begin{figure}[t]
  \centering
  \includegraphics[width=\columnwidth]{signals.pdf}
  \caption{(a) The drift offset of the hard-rod pulse in units of the detector width (schematic). For positive detuning, the pulse of $I,P$ leaves the detector band, whereas the $C$ pulse remains resonant. The curves show the drift without fluctuations. (b) Limiting real quadratures $\pm(4/5)\sin(3\Omega/5)$ of the two helices related by a half turn about $z$. They have identical longitudinal populations. The dashed line marks $\Omega=5\pi/6$.}
  \label{fig:signals}
\end{figure}

(i) \emph{Collision displacement} (Sec.~\ref{sec:obstruction}). For three fixed unit-rod loaders, the mechanical cutoff selects one band of a smooth velocity distribution. The drift from the selected band can be arbitrarily small, but any nonzero value eventually moves the pulse outside the detector. Deciding whether to measure the second marginal then requires deciding an exact equality. Sections~\ref{sec:positive} and~\ref{sec:extensions} locate this obstruction relative to ordinary mixing and controlled sources.

(ii) \emph{Reversible spin precession} (Sec.~\ref{sec:xxx}). Independent local preparation still leaves a transverse phase invisible to population measurements. On a ring we compare arbitrary smooth spin textures with the classical one-dimensional Schr\"odinger map, using only initial polarization and local-frame singlet defects. This gives the prediction radius over mixtures and resolves the initial torque at order $L^{-1}$.

The Supplemental Material gives the fixed-source and mixing estimates in Part~L and the controlled releases and spin comparison in Part~D.

\section{Undecidable One-versus-Two Boundary for Fixed Hard-Rod Loaders}
\label{sec:obstruction}

\subsection{Pinned physical loading and exact rank reduction}

Consider identical classical hard rods of unit diameter undergoing elastic velocity-exchanging collisions on $\mathbb{R}$. Fix an even train size $n$ and define the square-length scale and slow-pulse size
\begin{equation}
  L = \sqrt{n}, \qquad M = \lfloor L/256\rfloor, \qquad
  a_* = \lim_{n\to\infty}\frac{M}{L} = \frac{1}{256}.
  \label{eq:L_M_def}
\end{equation}
At $t=0$, place $n$ fast rods with left endpoints at $-4i$ ($1\le i\le n$) carrying random velocities $V_i>0$, and $M$ stationary slow rods at $2j$ ($0\le j<M$) with velocity $0$. Because consecutive fast rods are spaced by $4$ and slow rods by $2$, every configuration is strictly nonoverlapping. The fast velocities are loaded by a pinned local Gibbs device on a compact velocity band and released at $t=0$.

Fix a rational observation parameter $\kappa>0$ and set the encounter time to $t=3n/\kappa$. To solve the many-body dynamics exactly, subtract from each rod's physical coordinate its integer rank in the left-to-right ordering: assign rank $-i$ to fast rod $i$ and rank $j$ to slow rod $j$ (so adjacent rods have rank difference $1$). The resulting contracted free coordinates start at $-4i-(-i)=-3i$ for fast rods and $2j-j=j$ for slow rods. In contracted coordinates, elastic collisions between unit rods reduce to free ballistic crossing of point particles~\cite{Hubner2025} (Sec.~2). At time $t$, the unordered free positions are $\{tV_i-3i\}_{i=1}^n \cup \{j\}_{j=0}^{M-1}$. Sorting these free coordinates and adding back the integer ranks restores the exact physical left endpoints.

For continuous velocity distributions, coincidences occur with probability zero. Every fast coordinate $tV_i-3i$ that exceeds $j$ moves from the left of slow coordinate $j$ to its right, reducing the rank of slow velocity label $j$ by one. Hence slow velocity label $j$ ends at physical position $2j-S_j$, where (Supplement, Part~L, Sec.~L2, Eq.~(L4))
\begin{equation}
  S_j=\sum_{i=1}^n\mathbf1_{tV_i-3i>j},\quad
  \mathbb E S_0=n\mathbb E\min(V/\kappa,1)+O(1).
  \label{eq:Sj_exact}
\end{equation}
Integrating the count of indices $i<nV/\kappa$ against the common marginal gives the last equality, with rounding error at most one.

\subsection{Inverse-ray reduction and limiting total density}

Before specializing to the undecidable spectrum, we derive the exact square-length limiting observable for any fixed independent, identically distributed (i.i.d.) dimer loader whose common single-site velocity distribution has a bounded continuous density on a compact positive band (Supplement, Part~L, Sec.~L5.1, Eqs.~(L12)--(L13)). Let the detector window be centered at $-n\mu_*$ for a fixed drift parameter $\mu_*$, and let $f\in C^\infty(\mathbb{R})$ be an even test function satisfying $0\le f\le 1$, $f(u)=1$ for $|u|\le 3/16$, $f(u)=0$ for $|u|\ge 1/4$, and $f$ nonincreasing on $u\ge 0$ (constructed on transitions from $h(z)=e^{-1/z}\mathbf{1}_{z>0}$ as $h(1/4-|u|)/[h(1/4-|u|)+h(|u|-3/16)]$, Supplement, Part~D, Sec.~D2, Eq.~(5)). Denote $I_f = \int_{\mathbb{R}} f(u)\,du \in [3/8,1/2]$.

From the initial one- and two-site velocity marginals alone, define the threshold tail probability $p(u)$, pair covariance $C(u)$, normalized crossing variance $v$, mean crossing profile $\mu(y)$, and free fast density $r(y)$:
\begin{align}
  p(u) &= \Pr(V>\kappa u), \label{eq:invray_p} \\
  C(u) &= \Pr(V_1>\kappa u,\,V_2>\kappa u) - p(u)^2, \label{eq:invray_C} \\
  v &= \int_0^1 \bigl[p(u)\bigl(1-p(u)\bigr) + C(u)\bigr]\,du, \label{eq:invray_v} \\
  \mu(y) &= \int_0^1 p(u+y/3)\,du, \label{eq:invray_mu} \\
  r(y) &= -\mu'(y) = \frac{p(y/3)-p(1+y/3)}{3}. \label{eq:invray_r}
\end{align}
Note that $\mu(0)=\int_0^1 \Pr(V/\kappa>u)\,du = \mathbb{E}[\min(V/\kappa,1)]$ reproduces the leading drift in Eq.~\eqref{eq:Sj_exact}. Because $r(y)\ge 0$, the map $y\mapsto y-\mu(y)$ has derivative $1+r(y)\ge 1$ and therefore admits a unique inverse $y_*$ solving the scalar ray equation
\begin{equation}
  y_* - \mu(y_*) = -\mu_*, \qquad r_* = r(y_*).
  \label{eq:ray_inversion}
\end{equation}

\begin{proposition}[Inverse-ray square-length limit]
\label{prop:invray}
Under the i.i.d.\ dimer hypothesis above, with $Z\sim\mathcal{N}(0,1)$ and $y_*,r_*$ defined by Eq.~\eqref{eq:ray_inversion}, the limiting slow-pulse fraction normalized by $M$ is
\begin{equation}
  P_s = \frac{\mathbf{1}_{y_*=0}}{a_*}
  \int_0^{a_*} \mathbb{E}\bigl[f\bigl((2+r_*)u - \sqrt{v}Z\bigr)\bigr]\,du,
  \label{eq:Ps_limit}
\end{equation}
and the limiting unmarked total-density mean normalized by $L$ satisfies
\begin{equation}
  \lim_{n\to\infty}\frac{1}{L}\mathbb{E}\sum_x
  f\!\left(\frac{x+n\mu_*}{L}\right)=\frac{r_* I_f + a_*P_s}{1+r_*}.
  \label{eq:total_density_limit}
\end{equation}
\end{proposition}

\begin{proof}[Derivation of key steps]
For any fixed $y$, the count $N_f(>ny)=\sum_{i=1}^n \mathbf{1}_{\{tV_i-3i>ny\}}$ of fast free coordinates beyond $ny$ is a sum of $n/2$ independent dimer counts taking values in $\{0,1,2\}$. Its mean is $n\mu(y)+O(1)$ and its variance is at most $2n$. At $y=0$, replacing the two thresholds $3(2k-1)/t$ and $3(2k)/t$ within dimer $k$ by a common threshold costs $O(1/n)$ in probability because the single-site density is bounded; hence $\Var(S_0)/n \to v$. By the independent bounded-array central limit theorem (or Chebyshev's inequality when $v=0$), $(S_0 - n\mu(0))/L \Rightarrow \sqrt{v}Z$.

Around the inverse free ray $ny_*$, every scaled interval $ny_* + L[u_1,u_2]$ carries a fast count with mean $r_* L(u_2-u_1)+o(L)$ and variance $O(L)$, so its normalized count converges in probability to $r_*(u_2-u_1)$ simultaneously on compact sets by passing from a finite mesh via monotonicity. Rank restoration maps a free point at $ny_*+Lu$ to physical position $ny_*+Lu - N_f(>ny_*) + N_s(\le ny_*) + N_{\mathrm{tot}}((ny_*, ny_*+Lu])$ up to $O(1)$ endpoint rounding, where $N_s$ counts slow free points and $N_{\mathrm{tot}}$ counts all free points with a signed interval convention for $u<0$. Since $ny_* - n\mu(y_*) = -n\mu_*$ by Eq.~\eqref{eq:ray_inversion} and the anchor fluctuation is $O_P(L)$, the compression map from physical to free space is $1$-Lipschitz and keeps the detector preimage within $O_P(L)$ of $ny_*$.

When $y_*\ne 0$, the slow free points $[0,M)$ lie at distance $\Theta(n)$ from $ny_*$, so only the exterior fast density contributes and the scaled rank map is $u\mapsto (1+r_*)u - \text{shift}$, yielding physical intensity $r_*/(1+r_*)$ and hence $\frac{r_*}{1+r_*}I_f$. When $y_*=0$ (exact resonance $\mu_*=\mu(0)$), slow free points occupy $[0,a_* L]$ at unit free intensity, so the scaled rank map converges uniformly on compacts in law to
\begin{equation}
  \phi(u) = (1+r_*)u + \min\bigl(a_*,\max(0,u)\bigr) - \sqrt{v}Z.
  \label{eq:rank_map}
\end{equation}
The outer intensity is $r_* /(1+r_*)$ and the inner intensity is $(1+r_*)/(2+r_*)$. Their difference, $1/[(1+r_*)(2+r_*)]$, integrated over the image of $[0,a_*]$, gives the pulse term in Eq.~\eqref{eq:total_density_limit}. Packing bounds the normalized reading uniformly and permits averaging.

\end{proof}

Equation~\eqref{eq:total_density_limit} reveals the exact singular amplifier of square-length observations: the pulse term is switched on solely by the sharp indicator $\mathbf{1}_{y_*=0}$, equivalent to exact drift resonance $\mu_*=\mu(0)$.

\subsection{Fixed Diophantine spectrum and three Gibbs loaders}

We now construct three fixed, smooth local Gibbs velocity loaders whose exact resonance depends on membership in a nonrecursive set (Supplement, Part~L, Sec.~L1, Eqs.~(L1)--(L3)). Fix a recursively enumerable, nonrecursive subset $A\subset\mathbb{N}_0$. By the Davis--Putnam--Robinson--Matiyasevich (DPRM) representation theorem as formalized in Theorem~8.3 (p.~21) and Sec.~10.3 of Larchey-Wendling and Forster~\cite{LarcheyWendlingForster2020}, there exists a fixed polynomial Diophantine representation with a free parameter $m\in\mathbb{N}_0$. Introducing auxiliary nonnegative integer variables for intermediate monomials and moving negative terms to opposite sides yields a single fixed finite sum of squares of integral quadratic polynomials $F(m,r)\ge 0$, $r\in\mathbb{N}_0^d$, such that
\begin{equation}
  m\in A \iff \exists\, r\in\mathbb{N}_0^d:\; F(m,r)=0.
  \label{eq:dprm}
\end{equation}
All coefficients and the dimension $d$ of $F$ are fixed once and for all.

To embed Eq.~\eqref{eq:dprm} into a single-site density smooth on the allowed velocity band without asking the preparer to perform any search or test, define the band centers, widths, and normalized thermal weights
\begin{align}
  c_m &= 1 + \frac{1}{m+2}, \quad
  d_m = \frac{1}{8(m+2)(m+3)}, \nonumber \\
  w_m &= \frac{(m+2)(m+3)2^{-m-1}}{14}, \qquad m\in\mathbb{N}_0.
  \label{eq:band_params}
\end{align}
Since $\sum_{m=0}^\infty 2^{-m-1}=1$, $\sum_{m=0}^\infty m 2^{-m-1}=1$, and $\sum_{m=0}^\infty m^2 2^{-m-1}=3$, we have $\sum_{m=0}^\infty w_m = (3+5+6)/14 = 1$. Draw a band index $m$ with probability $w_m$ and draw each component $r_1,\dots,r_d\in\mathbb{N}_0$ independently with geometric thermal law $2^{-k-1}$. Define the doublet splitting coordinate
\begin{equation}
  z = \begin{cases}
    \dfrac{2F(m,r)-1}{2F(m,r)+1} & \text{(rare type } U\text{)}, \\[8pt]
    1 & \text{(rare type } B\text{)},
  \end{cases}
  \label{eq:doublet_z}
\end{equation}
select either $c_m + d_m z$ or $c_m + 2d_m - d_m z$ with equal probability $1/2$, and add an independent symmetric smooth jitter supported on $[-d_m/8, d_m/8]$ given by a scaled copy of the $C^\infty$ bump proportional to $\exp[-1/(1-u^2)]\mathbf{1}_{|u|<1}$.

The spectrum has three useful properties:
(1) \emph{Exact band mean and disjointness.} For every $(m,r)$, the conditional mean in band $m$ is identically $c_m+d_m$. Because $F\in\mathbb{N}_0$, we have $z=-1$ if $F=0$ and $z\in[1/3,1)$ if $F\ge 1$. Including jitter, band $m$ is supported inside $[c_m - 9d_m/8,\, c_m + 25d_m/8]$. Since $c_m - c_{m+1} = 8d_m$ and $d_{m+1}<d_m$, consecutive bands are strictly separated and accumulate only at $v=1$.
(2) \emph{$C^\infty$ smoothness across the accumulation point.} Each derivative of order $j$ of the scaled jitter adds a factor $d_m^{-1-j}$. Because $d_m^{-1}=8(m+2)(m+3)$ grows only polynomially while $w_m$ decays exponentially, the tail above band $M'$ is bounded by $C_j\sum_{m\ge M'} w_m d_m^{-1-j}$, converging rapidly for every $j\ge 0$.
(3) \emph{Effective finite-precision computability.} Truncating $m<M'$ and $r_i<R$ incurs an explicit error at most $C_j\sum_{m\ge M'}w_m d_m^{-1-j} + C'_j d\,2^{-R}$ in every derivative, and $\sum_{m\ge M'}w_m + d\,2^{-R}$ in total variation. No solver or oracle for $A$ enters the local loading recipe: each site samples elementary thermal levels and evaluates one fixed rational map.

Now set the fixed numerical constants
\begin{equation}
  \rho = 2^{-20}, \qquad \beta = 2^{-16}, \qquad a = \frac{1}{2048}.
  \label{eq:constants}
\end{equation}
Define three fixed independent-dimer preparations $I$, $P$, and $C$ on the fast train. At consecutive fast sites generate hidden fair binary labels $H/L$: in $I$ the labels are independent across all sites, whereas in $P$ and $C$ adjacent dimers $(2k-1,2k)$ are independent with within-dimer probabilities $(a, 1/2-a, 1/2-a, a)$ for $(HH, HL, LH, LL)$. Independently at every site, conditional on its label:
\begin{itemize}
  \item with weight $1-2\rho$, emit the main speed $1/16$ for $L$ and $3$ for $H$ (or $4$ for $H$ in $C$), plus smooth jitter of radius $\beta$;
  \item with weight $\rho$, emit a uniform velocity on $[1/32, 5]$;
  \item with weight $\rho$, emit the rare component of type $U$ in $I$ and $P$, and of type $B$ in $C$.
\end{itemize}
Each generator defines a positive, finite-range classical Gibbs loader on the compact velocity band $[1/32, 5]$: the common one-site density $b(v)$ is smooth and bounded below by $\rho/(5-1/32)$, and in $P$ and $C$ the dimer density ratio $b_2(v,v')/[b(v)b(v')]$ lies in $[4a, 2-4a]$ by conditioning on the two hidden bits. Thus $-\ln b(v)$ and $-\ln\{b_2(v,v')/[b(v)b(v')]\}$ are smooth bounded site and dimer potentials (with zero interaction for $I$). These are pinned Gibbs loaders for an incoming stream rather than unpinned equilibrium states of the gas.

$I$ and $P$ have \emph{identical} full one-site velocity laws at every site, whereas $C$ is separated at order one by its high peak around $4$. Conversely, two points identify all three mixing weights in any convex combination $\alpha_I I + \alpha_P P + \alpha_C C$: a single-site high interval around $4$ gives $\alpha_C$ after subtracting the known uniform contribution, and the joint dimer probability that both adjacent velocities lie in a high interval around $3$ separates $\alpha_I$ from $\alpha_P$ because the conditional high-band probabilities for $H$ and $L$ differ and the $H$-indicator covariance is $0$ in $I$ versus $a-1/4$ in $P$.

Fix the schedule index $h\in\mathbb{N}_0$ \emph{before} taking $n\to\infty$, and define the computable rational ray
\begin{equation}
  \kappa = c_h, \qquad t = \frac{3n}{c_h}, \qquad
  \mu_h = \mathbb{E}_C\bigl[\min(V/c_h, 1)\bigr].
  \label{eq:schedule}
\end{equation}
Because $C$ uses type $B$ ($z=1$), every band $m\le h$ lies wholly above $c_h$ while every band $m>h$ lies wholly below $c_h$. The rare contribution to $\mu_h$ is therefore $\sum_{m\le h} w_m + c_h^{-1}\sum_{m>h} w_m(c_m+d_m)$; the factor $(m+2)(m+3)$ in $w_m$ cancels the denominators in $c_m+d_m$, leaving a closed rational polynomial-geometric sum independent of $A$.

The kink of $\min(V/c_h,1)$ probes just band $h$ of the rare component. For $m<h$ both type $U$ and type $B$ saturate to $1$; for $m>h$ both lie in the linear region where symmetry around $c_m+d_m$ cancels $z$. Inside band $h$, if $F(h,r)\ge 1$ then $z\ge 1/3$, so the lower center $c_h+d_h z \ge c_h+d_h/3$ exceeds $c_h$ even after jitter of radius $d_h/8$, saturating to $1$ just as in type $B$. If $F(h,r)=0$, then $z=-1$, placing the lower component at $c_h-d_h$ (wholly below $c_h$) and the upper component at $c_h+3d_h$ (wholly above $c_h$), reducing the conditional crossing expectation from $1$ to $\frac{1}{2}(c_h-d_h)/c_h + \frac{1}{2} = 1 - d_h/(2c_h)$. Consequently, the exact drift detuning between $C$ and $I,P$ is (Supplement, Part~L, Sec.~L2, Eq.~(L5))
\begin{equation}
  \Delta_h = \mu_h - \mu_{I,P}(0)
  = \frac{\rho w_h d_h}{2 c_h}\Pr_r\bigl\{F(h,r)=0\bigr\}.
  \label{eq:detuning}
\end{equation}
Since every tuple $r\in\mathbb{N}_0^d$ carries strictly positive geometric weight, $\Delta_h>0$ if and only if $h\in A$, and $\Delta_h=0$ (exact resonance of $I$ and $P$) if and only if $h\notin A$. Source $C$ is resonant for every $h$.

\subsection{An unmarked total-density detector}

We observe a single unmarked physical total-density mean using identical weights across all preparations (Supplement, Part~L, Sec.~L3, Eq.~(L6)):
\begin{equation}
  Y_n = \frac{1+r_0}{M}\left[
    \sum_{\mathrm{all\;ends}\;x} f\!\left(\frac{x+n\mu_h}{L}\right)
    - b_0 L I_f\right],
  \label{eq:Yn_total}
\end{equation}
where $r_0=(1-2\rho)/6$ and $b_0=r_0/(1+r_0)$ subtract the background fast-rod density. Applying Proposition~\ref{prop:invray} directly to Eq.~\eqref{eq:Yn_total} gives the background correction:
\begin{equation}
  \lim_{n\to\infty}\mathbb{E}[Y_n] - P_s
  = \frac{r_*-r_0}{1+r_*}\left(\frac{I_f}{a_*} - P_s\right).
  \label{eq:bg_diff}
\end{equation}
Because $y\mapsto y-\mu(y)$ has derivative $\ge 1$, the inverse ray satisfies $|y_*|\le \Delta_h \le \rho$. Hence $c_h y_*/3 < 1/16-\beta$ while $c_h(1+y_*/3)\in(1-\rho,3/2+\rho)$, so the threshold interval $[c_h y_*/3,\, c_h(1+y_*/3)]$ always contains the entire low main peak and excludes the entire high main peak. By Eq.~\eqref{eq:invray_r}, the main component contributes exactly $(1-2\rho)\cdot\frac{1}{2}/3 = r_0$ to $r_*$, while the uniform and rare components contribute at most $2\rho/3$; thus $0\le r_*-r_0\le 2\rho/3$. Since $0\le P_s\le 1$ and $I_f/a_* = 256 I_f \le 128$, Eq.~\eqref{eq:bg_diff} yields
\begin{equation}
  \Bigl|\lim_{n\to\infty}\mathbb{E}[Y_n] - P_s\Bigr|
  \le \frac{256\rho}{3} = \frac{2^{-12}}{3} < 0.001
  \label{eq:bg_bound}
\end{equation}
uniformly across all three generators $I$, $P$, and $C$.

Next we bound the crossing variances $v$ in Eq.~\eqref{eq:invray_v}. Let $q_H(u)=\Pr(V>c_h u\mid H)$ and $q_L(u)=\Pr(V>c_h u\mid L)$. Conditioning a dimer in $P$ or $C$ on its hidden bit pair splits $\frac{1}{2}\Var(\mathbf{1}_{V_1>c_h u}+\mathbf{1}_{V_2>c_h u})$ into conditional variance plus the variance of the conditional mean:
\begin{align}
  p(u)\bigl(1-p(u)\bigr) + C(u)
  &= \frac{1}{2}\bigl[q_H(1-q_H) + q_L(1-q_L)\bigr] \nonumber \\
  &\quad + a(q_H-q_L)^2.
  \label{eq:var_integrand}
\end{align}
Outside the low-speed jitter strip $|c_h u - 1/16|\le \beta$ (whose $u$-length is $2\beta/c_h\le 2\beta$), both $q_H(1-q_H)$ and $q_L(1-q_L)$ are bounded by $2\rho$; inside that strip their average is at most $1/4$. Integrating over $u\in[0,1]$ yields
\begin{equation}
  v_{P,C} \le a + 2\rho + \frac{\beta}{2} < 0.0012.
  \label{eq:vPC_bound}
\end{equation}
In $I$, $C(u)=0$, and for $u\in[(1/16+\beta)/c_h, 1]$ (an interval of length at least $1-1/16-\beta$) we have $|p(u)-1/2|\le \rho$, whence
\begin{equation}
  v_I \ge \Bigl(\frac{1}{4}-\rho^2\Bigr)\Bigl(1-\frac{1}{16}-\beta\Bigr) > 0.23.
  \label{eq:vI_bound}
\end{equation}

On resonance ($\Delta_h=0$), $(2+r_*)a_* + 1/8 < (2+1/3)/256 + 1/8 < 3/16$. Hence whenever $|\sqrt{v}Z|\le 1/8$, the entire pulse argument in Eq.~\eqref{eq:Ps_limit} lies on the unit plateau $[-3/16,3/16]$ of $f$. Chebyshev's inequality therefore gives $P_s\ge 1 - 64 v_{P,C} > 1 - 64(0.0012) = 0.9232$ for $P$ and $C$. Conversely, in $I$, the support of $f$ has length $1/2$, so the Gaussian density bound yields $P_s \le (1/2)/\sqrt{2\pi v_I} < 0.5/\sqrt{2\pi(0.23)} < 0.45$.

\begin{table}[t]
\caption{Strict separation margins for the unmarked total-density observable $Y_n$ of Eq.~\eqref{eq:Yn_total} at tolerance $\varepsilon=0.1$ over the fixed three-source family $\{I,P,C\}$ and its convex hull, with schedule index $h\in\mathbb{N}_0$ fixed before $n\to\infty$.}
\label{tab:margins}
\begin{ruledtabular}
\begin{tabular}{lcc}
Regime & Order-1 minimax radius & Least order \\
\hline
$\Delta_h=0$ ($h\notin A$) & $>0.23$ ($I,P$ gap $>0.46$) & $2$ \\
$\Delta_h>0$ ($h\in A$)    & $<0.08$ (predict $C$ weight) & $1$
\end{tabular}
\end{ruledtabular}
\end{table}

Combining Eqs.~\eqref{eq:bg_bound}--\eqref{eq:vI_bound} yields the strict dichotomy summarized in Table~\ref{tab:margins}:
\begin{itemize}
  \item If $h\notin A$ ($\Delta_h=0$), $I$ and $P$ share the exact one-point record, yet $|\lim\mathbb{E}_P[Y_n] - \lim\mathbb{E}_I[Y_n]| > 0.9232 - 0.45 - 0.002 > 0.46$, so $r_1 > 0.23 > 0.1$ by Eq.~\eqref{eq:fiber_radius}. Two-point expectations identify the mixing weights $(\alpha_I,\alpha_P,\alpha_C)$ exactly, giving $r_2=0$ and least order $2$.
  \item If $h\in A$ ($\Delta_h>0$), $I$ and $P$ have $y_*\ne 0$, so $P_s=0$ and $|\lim\mathbb{E}_{I,P}[Y_n]|<0.001$, while $C$ stays resonant with $\lim\mathbb{E}_C[Y_n]\in[0.9222,1.001]$. Simply predicting the measured one-point weight $\alpha_C$ incurs error at most $64(0.0012)+0.001 < 0.08 < 0.1$ uniformly over the convex hull. Order $0$ fails because $C$ versus $I$ has gap $>0.92$. Thus the least order is $1$.
\end{itemize}

\begin{theorem}[Undecidable least order for three fixed local loaders]
\label{thm:undecidable}
For identical unit hard rods with the fixed loading apparatus, the three fixed smooth independent-dimer Gibbs loaders $I,P,C$ (or their convex hull), the unmarked total-density observable $Y_n$ of Eq.~\eqref{eq:Yn_total}, and absolute tolerance $\varepsilon=0.1$ on the square-length clock, the least $k$-point information order as a function of the computable rational observation schedule $(\kappa,\mu_h)=(c_h,\mu_h)$ is always $1$ or $2$ with the strict margins in Table~\ref{tab:margins}, and there is no total algorithm deciding which value occurs. The lower bounds hold even when the limit $n\to\infty$ is taken separately for each generator.
\end{theorem}

The complete proof, including finite truncation bounds and two-point estimators, is given in Supplement, Part~L, Secs.~L1--L3. Note the precise role of the record definition: order $k$ counts distinct physical sites in the $k$-point velocity-resolved density, not an arbitrary joint function of an adjacent dimer treated as a single datum (allowing a complete dimer marginal as one datum makes order one always suffice here; full sliding windows are addressed in Sec.~\ref{sec:extensions}).

\subsection{Limiting decision versus finite-horizon computation}

At any fixed finite horizon $n$, the pulse expectation within each generator is determined by multiplying its independent dimer threshold generating polynomials and pairing the coefficients with $f$ (Supplement, Part~L, Sec.~L2). Coupling independent dimers shows that replacing the exact dimer velocity law by a finite truncation incurs an error bounded by $n$ times the dimer total-variation error. Because the level weights in Eq.~\eqref{eq:band_params} and the geometric $r$-weights decay exponentially, retaining only $O(\log(n/\epsilon))$ levels per mode computes the finite-$n$ pulse mean to arbitrary precision $\epsilon$ (and the total-density mean $Y_n$ with an $(n+M)/M=O(\sqrt{n})$ overhead, still requiring only logarithmic cutoffs).

The microscopic interaction (unit hard rods), the local Gibbs loaders, and every finite-precision approximation to all local densities and their derivatives are fixed and effectively computable. What fails is an effective \emph{exact equality test} $\Delta_h=0$ in the unbounded thermal level series, amplified into an $O(1)$ macroscopic dichotomy by the ratio $L=\sqrt{n}$ of flight distance to detector width (Fig.~\ref{fig:signals}(a)). Indeed, for any positive detuning $\Delta_h>0$, hitting the detector requires $S_0\ge n\mu_h - L/4$ (since $S_j\le S_0$), which by Chebyshev's inequality occurs with probability at most $2/(L\Delta_h-1)^2 + o(1)$ once $L\Delta_h>1$ (Supplement, Part~L, Sec.~L4). Thus the critical parameter is $L\Delta_h$, not a tolerance shrinking with a small signal. Supplying either a certified finite level cutoff, an exact resonance identity, or a positive lower bound separating nonzero detunings eliminates the obstruction immediately.

Two comparisons sharpen this boundary. First, in quantum thermalization, Shiraishi and Matsumoto~\cite{ShiraishiMatsumoto2020} (Theorems~1--2) proved undecidability of long-time local averages by encoding a reversible machine into a family of variable Hamiltonians; here the integrable dynamics and the local preparations are completely fixed, only a rational observation ray varies, and the undecidable quantity is the minimal initial record order itself. Second, if a real observation ray $p_*$ is supplied only by arbitrary finite-precision intervals rather than exact rationals, even ordinary fixed rational Bernoulli dimers exhibit a discontinuous order map at the resonant ray $p_*=1/2$ (Supplement, Part~L, Sec.~L8): finite interval measurements cannot certify exact resonance against nearby off-resonant rays, whereas an exact rational comparison solves that example immediately. Theorem~\ref{thm:undecidable} is strictly stronger, holding for exact computable rational schedules.

\section{Effective Decisions for Ordinary Mixing Sources and Gibbs Domains}
\label{sec:positive}

We next derive direct initial-data decision procedures for ordinary uniformly mixing sources, piecewise-polynomial velocity spectra, finite-state mixtures, and canonical generalized Gibbs domains.

\subsection{Complete encounters and uniform mixing bounds}

Consider complete encounters in two integrable models at even train size $n$ and $t=100n$ (Supplement, Part~D, Sec.~D2, Eqs.~(3)--(5)). Let $B_i\in\{0,1\}$ be the initial occupation indicator of fast slot $i$ ($1\le i\le n$) and let $S=\sum_{i=1}^n B_i$ be the total incoming fast count.
\begin{itemize}
  \item \emph{Unit hard rods}: fast rods of velocity $1$ start at $-20i$ if $B_i=1$, and slow rods of velocity $0$ start at $x_j>0$ spaced by at least $2$ and ending by $3n$. Rank reduction puts every slow velocity label at exact physical position $x_j - S$ at time $t$, with all fast rods far to the right.
  \item \emph{Binary box-ball system}: in loaded fast slots place a $2$-soliton (two adjacent balls) starting at $-20i$, and place $M\le n$ $1$-solitons of free speed one (single balls) at $20j$ ($1\le j\le M$). Under the standard unlimited left-to-right carrier dynamics~\cite{FukudaOkadoYamada1999} (Theorem~4.6 and scattering examples), each two-body overtaking advances the $2$-soliton by $2$ and retards the $1$-soliton by $2$ relative to free motion. A finite-train induction verifies that within-species spacing stays at least $20$ throughout the evolution, so the carrier empties between colliding pairs and every $1$-soliton finishes at exact position $20j + t - 2S$ uniformly in every loading (Supplement, Part~D, Sec.~D2, Eq.~(4)).
\end{itemize}
In both models, an unmarked physical density readout supported on the slow cloud depends on the initial state exclusively through the scalar count $S$: at Euler scale with a smooth test on scale $n$ it takes the exact form $Y=A_n(S/n)$ with uniformly bounded first three derivatives, while at square-length scale $L=\sqrt{n}$ around reference density $p_*$ and offset $R$ it takes the form
\begin{equation}
  Y_n = \frac{1}{M}\sum_{j=1}^M
  f\!\left(u_j + R - \frac{S - np_*}{L}\right),
  \label{eq:complete_sqlen}
\end{equation}
where the pulse is prepared with the D2 spacings and sizes and $u_j$ are the scaled initial slow offsets ($0\le u_j\le 1/64$).

Now take any fixed finite list (or compact minorized class) of stationary finite-state hidden Markov loaders with independent emissions conditional on the state and common Doeblin minorization $P_{ij}\ge \delta \nu_j$, $\delta>0$ (this includes finite-range one-dimensional strictly positive Gibbs chains after grouping the interaction range and normalizing by the Perron right eigenvector, as well as independent finite cells; Supplement, Part~L, Sec.~L5.2). Let $p_n = n^{-1}\mathbb{E}[S]$ and $v_n = n^{-1}\Var(S)$. For a stationary source with stationary row $\lambda$, conditional emission mean vector $g$, $p=\lambda g$, and $g_0=g-p$, summing the lag covariances gives the explicit initial variance rate (Supplement, Part~L, Sec.~L5.2, Eq.~(L7))
\begin{equation}
  v = p(1-p) + 2\bigl\langle g_0,\, P(I-P+\mathbf{1}\lambda)^{-1}g_0\bigr\rangle_\lambda,
  \label{eq:var_markov}
\end{equation}
with $v_n = v + O(n^{-1})$.

Uniform minorization yields quantitative fourth-moment and Gaussian-approximation bounds strictly from the initial preparation, with no closure assumption at positive time. For centered bounded emissions $X_i=B_i-\mathbb{E}[B_i]$, coupling after a common minorization reset shows that splitting a bounded product across a gap $d$ costs at most $C(1-\delta)^d$. For $i\le j\le k\le l$, splitting off the first or last factor bounds $|\mathbb{E}[X_i X_j X_k X_l]|\le C(1-\delta)^{\max(j-i,l-k)}$, and summing over indices proves $\mathbb{E}[(S-\mathbb{E}S)^4]\le C n^2$ and $\Var(\sum_{i\in I}X_i)\le C|I|$ uniformly. Deleting gaps of length $C_\delta\log n$ between blocks of length $b=\lfloor n^{1/3}\rfloor$, coupling retained blocks to independent copies with failure probability $\le n^{-4}$, and replacing each block sequentially by an independent matching Gaussian via third-order Taylor expansion proves a smooth-test normal approximation error of $O(n^{-1/6}\sqrt{\log n})$, uniform across translations and even as $v_n\to 0$ (Supplement, Part~L, Sec.~L5.2).

Three direct initial-data decision formulas follow:
(1) \emph{Euler and first gradient correction.} Expanding $A_n(S/n)$ around $p_n$ and controlling the remainder by the initial third absolute moment $\mathbb{E}[|S-\mathbb{E}S|^3]\le C n^{3/2}$ yields (Supplement, Part~L, Sec.~L5.2, Eq.~(L8))
\begin{equation}
  \mathbb{E}[Y] = A_n(p_n) + \frac{v_n}{2n} A_n''(p_n) + O(n^{-3/2}).
  \label{eq:euler_grad}
\end{equation}
Using the actual finite-$n$ mean $p_n$ retains endpoint and quadrature biases at the same order. Thus $k=1$ always suffices at Euler scale. At first gradient order $1/n$ over a fixed stationary list (assuming $A_n''\to A''$ at each $p$), Eq.~\eqref{eq:stability} gives the sharp scaled one-point minimax radius (Eq.~(L9))
\begin{equation}
  \lim_{n\to\infty} n\,r_1(n)
  = \frac{1}{4}\max_{\mathrm{groups}}
  \bigl|A''(p)\bigr|\bigl(\max v - \min v\bigr),
  \label{eq:grad_radius}
\end{equation}
maximized over groups sharing the same one-site record; the two extremal sources within the attaining group witness necessity, and $k=2$ suffices (or $k=1$ if a verified Gibbs law fixes $v$ from $p$).

(2) \emph{Square-length Gaussian blurring.} Applying the $O(n^{-1/6}\sqrt{\log n})$ smooth-test bound to Eq.~\eqref{eq:complete_sqlen} gives the static predictor (Eq.~(L10))
\begin{equation}
  G_n=\frac{1}{M}\sum_{j=1}^M\mathbb E
  f\bigl(u_j+R-\sqrt{n}(p_n-p_*)-\sqrt{v_n}Z\bigr),
  \label{eq:Gn_blur}
\end{equation}
where $Z$ is standard normal. For fixed stationary sources, the limit vanishes off $p=p_*$ and equals the uniform average over $u_j$ with variance $v$ on $p=p_*$. Decisions depend on the fiber half-range of $G_n$ (not of $v$ alone): for rational or algebraic $p,p_*$ the resonance check $p=p_*$ is finite, and on compact semialgebraic parameter sets with rational transfer matrices, the finite-$n$ static radii for effective smooth tests are computable to arbitrary accuracy by real quantifier elimination and polynomial enclosures of Eq.~\eqref{eq:Gn_blur}.

(3) \emph{Partial passage with continuous spectra.} For partial encounters in the apparatus of Sec.~\ref{sec:obstruction} with arbitrary piecewise-polynomial one- and two-site velocity densities having rational coefficients and rational breakpoints, for a rational schedule the resonance check $\mu(0)=\mu_*$ in Eq.~\eqref{eq:ray_inversion} reduces to exact finite rational arithmetic, and the remaining integrals in Eqs.~\eqref{eq:invray_p}--\eqref{eq:total_density_limit} are computable to any strict margin (Supplement, Part~L, Sec.~L5.1). Equally, if the detector follows the \emph{measured} mean ray of a single source, $\mu_*=\mu(0)$ holds by construction.

\subsection{Convex hulls of finite lists and canonical Gibbs domains}

Passing from a finite list of $N$ stationary sources to its convex hull (allowing an unknown classical mixture across the list) replaces within-group range maximization by an exact linear program (Supplement, Part~L, Sec.~L5.2, Eq.~(L11)). Compute the static prediction vector $g=(g_1,\dots,g_N)$ \emph{separately in each column before mixing}, using $A_n$, Eq.~\eqref{eq:euler_grad}, Eq.~\eqref{eq:Gn_blur}, or Eq.~\eqref{eq:total_density_limit}. Let $R_k$ be the matrix whose columns are the exact $k$-point initial records of the $N$ sources, augmented with the all-ones row. By linearity of expectations and Eq.~\eqref{eq:fiber_radius}, the static minimax radius over the convex hull $\Delta_N$ is
\begin{equation}
  r_k^{\mathrm{stat}}
  = \frac{1}{2}\max\bigl\{g\cdot(u-v) : u,v\in\Delta_N,\; R_k u = R_k v\bigr\},
  \label{eq:lp_radius}
\end{equation}
and uniform approximation error $\delta_n$ transfers unchanged by convexity. For finite-alphabet stationary hidden Markov loaders of total direct-sum hidden dimension $D$, the Cayley--Hamilton theorem reduces every lag power in $R_k$ to exponents $1,\dots,D$ (or $0,\dots,D-1$ when zero gap is included), and closing the span of the terminal all-ones vector under symbol transition matrices terminates in at most $D-1$ steps. Hence contiguous words of length at most $D-1$ already separate every distinct observable process on the list, giving, for decidable coefficient arithmetic, a finite stopping bound for Eq.~\eqref{eq:lp_radius}.

Finally, compare mixing classes with a genuine single local generalized Gibbs state (Supplement, Part~L, Sec.~L6). Prepare a canonical hard-rod box of length $bn$ ($b>1$) containing $n$ unit rods with velocities in $\{0,1\}$; a single Gibbs rapidity multiplier for the additive unit-velocity charge makes the ordered velocity labels i.i.d.\ Bernoulli($p$), strictly independent of the uniform hard-core positions. After an empty gap of length $bn$, place a second canonical box of $m\le n$ stationary rods (length $bn$ for Euler/gradient scales, or length $b\sqrt{n}$ and $m=\lfloor\sqrt{n}\rfloor$ for a pulse). Upon releasing the walls, by $t=10bn$ every unit-speed label has overtaken the second box, translating every second-box slow label by $-S$ while first-box slow labels remain separated to the left by the $b>1$ gap. For a single allowed Gibbs multiplier, the one-point record fixes $p$ and hence the entire binomial law of $S$, so $k=1$ predicts all three scales. More generally, whenever the log-weight of a finite-volume Gibbs family lies in the affine span of the recorded observables on a common support, equal recorded expectations force the symmetrized relative entropy $D(\rho_1\|\rho_2)+D(\rho_2\|\rho_1)$ to vanish, fixing the state uniquely. If a fitted state has residual \emph{volume-total} relative entropy $\xi$, Pinsker's inequality bounds any bounded observable error at unitary time by $\|O\|\sqrt{2\xi}$; a small entropy \emph{density} alone does not yield that control at gradient precision $O(1/n)$. Moreover, allowing correlated velocity-label dimers conditional on the same $p$ preserves the entire one-particle density while retaining the curvature variance gap of Eq.~\eqref{eq:grad_radius}, and mixing distinct Gibbs multipliers requires averaging over the mixing law rather than plugging the mean $p$ into a single-Gibbs formula.

\section{Controlled sources and unbounded memory}
\label{sec:extensions}

In the following variants the worst preparation is chosen separately at each size.

\emph{Controlled stochastic words.} Rote's strict cutpoint theorem~\cite{Rote2025} (Theorem~1(b), Secs.~2.7--2.10) gives six fixed positive rational doubly stochastic matrices of size seven for which existence of a word $w$ with $\delta_w=\pi M_w e-1/7>0$ is undecidable on rational initial rows $\pi$. A positive word followed by $r$ damping steps gives a loading probability $p=1/2+(127/128)^r\delta_w/4096$. A choice of $r$ within the total allowance $256\lceil\log_2 n\rceil$ puts $\sqrt n(p-1/2)$ between $6(127/128)$ and 6 for every sufficiently large $n$. A fixed positive drift would overshoot the detector. The controlled branch pairs distant slots $(B_i,B_{i+n/2})$ to suppress variance; the independent branch allows all $p\in[1/4,3/4]$. In one setting each sublinear window sees the same independent slot law at matched $p$. With windows covering at least one slot, deciding order one versus two at error $0.1$ is undecidable in both D2 systems (Supplement D0--D3).

For mixtures of settings, D3.1 proves two-window sufficiency when $\sqrt{n}\ll w_n\ll n$. Two matched windows provide mixed moments $\mathbb E[p^jP_{10}]$, with $P_{10}$ the pair probability, in addition to $\mathbb E[p^j]$. A polynomial approximation of the branch interpolation in Eq.~(8) of Part~D has error $O(\sqrt n/w_n)$. At gradient resolution a detector kink also gives an obstruction, whereas effective smooth curvature and the explicit nets of this controller allow decisions at strict margins (D5).

\emph{Exchangeable loading and unbounded-order parity chains (Secs.~D4.1--D4.2).} Under mixtures of independent loads---drawing $p$ from an unknown probability measure on $[1/4,3/4]$ and loading slots independently---the $k$-slot record is the exact moment vector through degree $k$, and Hahn--Banach splitting of a norming signed measure proves that the sharp minimax radius for any response $g_n(p)=\mathbb{E}_p[W_n(S)]$ equals the uniform polynomial approximation distance $E_k(g_n)=\inf_{\deg P\le k}\|g_n-P\|_\infty$ (Sec.~D4.1). Every finite order $m$ is realized at Euler scale by degree-$m$ polynomial tests (with limiting degree-$(m-1)$ error $2(1/8)^m$ for unit shift), while at the square-length moving peak any $k=o(\sqrt{n})$ fails at tolerance $0.1$ (by Bernstein's polynomial inequality) and $k/\sqrt{n}\to\infty$ suffices.

Even without macroscopic mixtures, Sec.~D4.2 constructs a reversible, nearest-neighbor hidden Markov chain parameterized by a layer count $m\ge 2$ and an internal parity sector (even or odd). At each refresh (rate $\gamma_m=b^{-4m}$, $b=128$) the chain draws $m$ independent binary levels with odds $b^{-l}$ ($0\le l<m$) conditioned on the chosen parity of their sum $J$, otherwise copying the previous $J$, and emits fast slots independently at rate $p_J = 1/2 + b^{J-m}/4$. Its transition kernel $P=(1-\gamma_m)I+\gamma_m\mathbf{1}\pi$ obeys detailed balance and satisfies the Markov contraction inequality with rate $1-\gamma_m$ on its allowed support for all $m\ge 2$ and both parities---including the odd $m=2$ singleton parity sector where the allowed support consists of the single state $J=1$ and contraction holds trivially. Because the generating-function difference of $J$ between the two sectors vanishes at $z=b^s$ for all $0\le s<m$ (Supplement, Part~D, Sec.~D4.2, Eq.~(9)), the even and odd preparations match identically on every subset of fewer than $m$ slots at arbitrary separations. Yet at resonant train scale $L=24b^m$ ($n=L^2$), the refresh probability $O(n\gamma_m)$ vanishes and their square-length readings differ by more than $0.24$, so no fixed finite order suffices uniformly when internal levels and correlation lengths are unbounded.

\section{Smooth textures in the spin-half XXX chain}
\label{sec:xxx}

We now turn to the second main result of this work: a rigorous microscopic-to-macroscopic comparison theorem for arbitrary smooth spin textures in a quantum magnet, demonstrating how reversible transverse phase rather than uncertain collision displacement governs the least initial information order. Throughout this section, $L$ denotes the ring circumference, $h=1/L$ is the lattice spacing, and boldface letters denote three-component vectors in $\mathbb{R}^3$.

\subsection{Exchange and the classical Schr\"odinger map}

Consider the periodic spin-half isotropic ferromagnetic Heisenberg (XXX) chain of $L$ sites with Hamiltonian
\begin{equation}
  H = \sum_{j=1}^L P^-_{j,j+1}, \qquad
  P^-_{j,j+1} = \frac{1 - \boldsymbol{\sigma}_j\cdot\boldsymbol{\sigma}_{j+1}}{4},
  \label{eq:xxx_H}
\end{equation}
where $\boldsymbol{\sigma}_j=(\sigma_j^x,\sigma_j^y,\sigma_j^z)$ are Pauli matrices at site $j\in\mathbb{Z}/L\mathbb{Z}$ and $P^-_{j,j+1}$ is the nearest-neighbor singlet projector. Write spatial averages as $\overline{a_j} = L^{-1}\sum_{j=1}^L a_j$ and normalized inner products as $(\mathbf{a},\mathbf{b}) = \overline{\mathbf{a}_j\cdot\mathbf{b}_j}$.

The classical continuum dynamics on the unit circle $\mathbb{R}/\mathbb{Z}$ is the one-dimensional Schr\"odinger map (isotropic Landau--Lifshitz) flow
\begin{equation}
  \mathbf{N}_s = \frac{1}{2}\,\mathbf{N}\times\mathbf{N}_{xx}, \quad
  |\mathbf N|=1.
  \label{eq:schrodinger_map}
\end{equation}
Set $\mathbf n_j(t)=\mathbf N(jh,h^2t)$. By Theorem~1.4 and Remark~1.5 (periodic case) of Rodnianski, Rubinstein, and Staffilani~\cite{RodnianskiRubinsteinStaffilani2008}, smooth periodic initial textures $\mathbf{N}(\cdot,0)$ generate global smooth solutions on every compact time interval $[0,T]$. Supplement D6 gives uniform bounds and continuity on compact smooth initial families. In contrast to the long-range mean-field spin-wave scaling studied by Moser, Prets, and Spitzer~\cite{MoserPretsSpitzer1999} (pp.~1--3, Eqs.~(1)--(3)), Eq.~\eqref{eq:xxx_H} has fixed nearest-neighbor exchange and spin $1/2$, so correlations across adjacent sites cannot be neglected by a global mean-field hypothesis.

Let $\rho(t)=e^{-iHt}\rho(0)e^{iHt}$ be the exact quantum state, $\mathbf{m}_j(t)=\langle\boldsymbol{\sigma}_j\rangle$, and $\mathbf{u}_j=\mathbf{m}_j-\mathbf{n}_j$. Define the mean polarization deficit
\begin{equation}
  d_j(t) = 1 - \mathbf{n}_j(t)\cdot\mathbf{m}_j(t), \qquad
  d(t) = \overline{d_j(t)}.
  \label{eq:deficit_def}
\end{equation}
At each rescaled time $s=h^2 t$, choose smooth proper orthogonal local frames $O_j\in SO(3)$ mapping north $\mathbf{e}_3=(0,0,1)^T$ to the target spin $O_j\mathbf{e}_3 = \mathbf{n}_j(t)$ with $\|O_j - O_{j+1}\| \le C h$ (constructed by parallel transport around $\mathbb{R}/\mathbb{Z}$ followed by a uniform azimuthal rotation about $\mathbf{e}_3$ to close the loop; frames are chosen separately at each $s$ and are never differentiated in time). Define the locally rotated Pauli operators $\boldsymbol{\tau}_j = O_j^T\boldsymbol{\sigma}_j$ and the mean local-frame singlet probability
\begin{equation}
  e_j(t) = \left\langle \frac{1-\boldsymbol{\tau}_j\cdot\boldsymbol{\tau}_{j+1}}{4}\right\rangle,
  \qquad e(t) = \overline{e_j(t)}.
  \label{eq:singlet_def}
\end{equation}
For the pure product state $|\psi(0)\rangle = \bigotimes_{j=1}^L |\mathbf{n}_j(0)\rangle$ aligned with the initial texture, both $d(0)=0$ and $e(0)=0$ vanish identically.

\begin{theorem}[Local-relative-energy comparison for arbitrary smooth textures]
\label{thm:xxx}
Let $\mathbf{N}(x,s)$ be a smooth periodic solution of Eq.~\eqref{eq:schrodinger_map} on $[0,T]$. There exists a constant $C_T>0$, depending only on $T$ and smooth norms of $\mathbf{N}$ through six spatial derivatives, such that for every initial density matrix $\rho(0)$ and every $0\le t\le T L^2$,
\begin{equation}
  d(t) + L^2 e(t) \le C_T\bigl\{d(0) + L^2 e(0) + L^{-2/3}\bigr\}.
  \label{eq:xxx_main}
\end{equation}
Moreover, if $\mathbf{N}$ is replaced by any smooth periodic unit trial map satisfying $\|\mathbf{N}_s - \frac{1}{2}\mathbf{N}\times\mathbf{N}_{xx}\|_{C_x^2}\le \epsilon$ on $[0,T]$, the same inequality holds with an added term $C_T\epsilon$ on the right-hand side.
\end{theorem}

Theorem~\ref{thm:xxx} (Supplement, Part~D, Sec.~D6, Eq.~(11)) imposes no factorization or Gaussian-closure assumption at positive times and uses no large-time quantum propagator estimate as input. The central technical obstacle it resolves is that pair coherences near a product state could naively cost $O(d^{1/2})$ linearly in the spin current, which would blow up on the square-length clock $t=TL^2$.

\subsection{Local-frame bond inequalities}

Let $\mathbf{z}=\mathbf{e}_3$, and define the real $3\times 3$ centered local-frame bond correlation matrix
\begin{equation}
  C_j = \bigl\langle (\boldsymbol{\tau}_j - \mathbf{z})(\boldsymbol{\tau}_{j+1} - \mathbf{z})^T\bigr\rangle.
  \label{eq:Cj_def}
\end{equation}
Because $\boldsymbol{\tau}_j$ and $\boldsymbol{\tau}_{j+1}$ act on distinct sites, $C_j$ is real. Its symmetric and skew-symmetric parts obey two bounds (Supplement, Part~D, Sec.~D6.1, Eq.~(12)): for every integer block size $2\le b<L/2$,
\begin{align}
  \overline{\|\skewop C_j\|} &\le C\sqrt{ed}, \label{eq:skew_bound} \\
  \overline{\|C_j\|} &\le C\bigl(d + b^{-1} + b\sqrt{e}\bigr). \label{eq:full_C_bound}
\end{align}

\emph{Derivation of Eq.~\eqref{eq:skew_bound}.} The skew-symmetric part of $C_j$ is encoded by the expectation of the vector operator $\mathbf{K}_j = \boldsymbol{\tau}_j\times\boldsymbol{\tau}_{j+1} - \mathbf{z}\times(\boldsymbol{\tau}_{j+1}-\boldsymbol{\tau}_j)$. Direct inspection shows two algebraic symmetries: first, $\mathbf{K}_j$ is odd under exchanging sites $j$ and $j+1$ in the local frames, so it maps the two-site triplet subspace solely into the singlet subspace and vice versa; second, every component of $\mathbf{K}_j$ annihilates the two-up state $|\uparrow\uparrow\rangle$ (for example, $K_j^x|\uparrow\uparrow\rangle = (\tau_j^y\tau_{j+1}^z-\tau_j^z\tau_{j+1}^y+\tau_{j+1}^y-\tau_j^y)|\uparrow\uparrow\rangle = 0$). Consequently, $\mathbf{K}_j$ connects only the local singlet projector $\tilde{P}^-_{j,j+1}$ (whose expectation is $e_j$) to the complementary triplet projector $P_{\mathrm{trip},\perp}$ orthogonal to $|\uparrow\uparrow\rangle$. Evaluating $1-\tau_j^z + 1-\tau_{j+1}^z$ on the four two-spin basis states gives $2P_{\mathrm{trip},\perp}\le (1-\tau_j^z)+(1-\tau_{j+1}^z)$, whence $\langle P_{\mathrm{trip},\perp}\rangle \le (d_j+d_{j+1})/2$. Applying Cauchy--Schwarz between the two orthogonal blocks gives $|\langle\mathbf{K}_j\rangle|\le C\sqrt{e_j(d_j+d_{j+1})}$, and averaging over $j$ with Cauchy--Schwarz yields Eq.~\eqref{eq:skew_bound}.

\emph{Derivation of Eq.~\eqref{eq:full_C_bound}.} Fix any unit vector $\mathbf{v}\in\mathbb{R}^3$ and put $A_i = \mathbf{v}\cdot(\boldsymbol{\tau}_i-\mathbf{z})$, so $\|A_i\|\le 2$. On a contiguous block of $b$ sites starting at $j$, positivity of $(\sum_{i=j}^{j+b-1} A_i)^2$ implies
\begin{equation}
  \frac{1}{b(b-1)}\sum_{\substack{j\le i,l<j+b \\ i\ne l}} \langle A_i A_l\rangle
  \ge -\frac{4}{b-1}.
  \label{eq:block_pos}
\end{equation}
Each ordered pair $(i,l)$ in the block can be transported to the initial bond $(j,j+1)$ by a permutation unitary $V$ built from adjacent local-frame swaps $U_k = 1 - 2\tilde{P}^-_{k,k+1}$, using each bond $k\in\{j,\dots,j+b-2\}$ at most a fixed number of times. Because $\|(U_k-1)\rho^{1/2}\|_2 = \bigl[\Tr(4\tilde{P}^-_{k,k+1}\rho)\bigr]^{1/2} = 2\sqrt{e_k}$, telescoping $V-1$ with the unitary prefix on the left of every difference evaluates every increment on the \emph{same} instantaneous state $\rho$, giving $\|(V-1)\rho^{1/2}\|_2 \le C\sum_{k=j}^{j+b-2}\sqrt{e_k}$. Hence every eigenvalue of $\sym C_j$ is bounded below by $-\lambda_j$ with $\lambda_j = C(b^{-1} + \sum_{k=j}^{j+b-2}\sqrt{e_k})$. On the other hand, its trace satisfies the exact identity
\begin{equation}
  \Tr(\sym C_j) = \bigl\langle(\boldsymbol{\tau}_j-\mathbf{z})\cdot(\boldsymbol{\tau}_{j+1}-\mathbf{z})\bigr\rangle
  = d_j + d_{j+1} - 4e_j.
  \label{eq:trace_C}
\end{equation}
Since $e_j\ge 0$, every eigenvalue of $\sym C_j$ lies in $[-\lambda_j,\, d_j+d_{j+1}+2\lambda_j]$, bounding $\|\sym C_j\|\le d_j+d_{j+1}+2\lambda_j$. Averaging over $j$, using $\overline{\sqrt{e_j}}\le \sqrt{e}$, and combining with Eq.~\eqref{eq:skew_bound} establishes Eq.~\eqref{eq:full_C_bound}.

\subsection{Relative energy, current remainder, and closure}

Let $\Delta \mathbf{a}_j = \mathbf{a}_{j+1}-2\mathbf{a}_j+\mathbf{a}_{j-1}$ be the unscaled discrete Laplacian and $\nabla^-\mathbf{r}_j = \mathbf{r}_j-\mathbf{r}_{j-1}$. Define the discrete classical energy $E(\mathbf{n})$, molecular field $B(\mathbf{n})$, discrete Landau--Lifshitz drift $F(\mathbf{n})$, and tangent-subtracted local relative energy $R$:
\begin{align}
  E(\mathbf{n}) &= \frac{1}{8}\overline{|\mathbf{n}_{j+1}-\mathbf{n}_j|^2}, \qquad
  B(\mathbf{n}) = -\frac{1}{4}\Delta\mathbf{n}, \nonumber \\
  F(\mathbf{n}) &= \frac{1}{2}\mathbf{n}\times\Delta\mathbf{n}, \qquad
  R = \frac{\langle H\rangle}{L} - E(\mathbf{n}) - \bigl(B(\mathbf{n}),\mathbf{u}\bigr).
  \label{eq:rel_energy_def}
\end{align}
Subtracting the tangent linear functional $(B(\mathbf{n}),\mathbf{u})$ is decisive. Expanding $\boldsymbol{\sigma}_j = \mathbf{n}_j + (\boldsymbol{\sigma}_j-\mathbf{n}_j)$ in Eq.~\eqref{eq:xxx_H}, shifting summation indices, and using $\mathbf{n}_j\cdot\mathbf{u}_j = -d_j$ produces
\begin{equation}
  R = \frac{1}{4}\Bigl(2d - \overline{\Tr\bigl(O_j^T O_{j+1} C_j^T\bigr)}\Bigr).
  \label{eq:R_exact}
\end{equation}
By Eq.~\eqref{eq:trace_C}, $\frac{1}{4}(2d-\overline{\Tr C_j}) = e$, so
\begin{equation}
  R - e = -\frac{1}{4}\overline{\Tr\bigl((O_j^T O_{j+1} - I) C_j^T\bigr)}.
  \label{eq:R_minus_e}
\end{equation}
Write $W_j = O_j^T O_{j+1}-I$. Because $O_j^T O_{j+1}$ is orthogonal and $\|W_j\|\le Ch$, the identity $W_j + W_j^T = -W_j^T W_j$ implies $\|\sym W_j\| = O(h^2)$ while $\|\skewop W_j\| = O(h)$. Since $\skewop W_j$ pairs exclusively with $\skewop C_j$ in Eq.~\eqref{eq:R_minus_e}, inserting Eqs.~\eqref{eq:skew_bound}--\eqref{eq:full_C_bound}, optimizing the block length at $b=\lfloor h^{-2/3}\rfloor$, and applying Young's inequality yields (Supplement, Part~D, Sec.~D6.2, Eq.~(13))
\begin{align}
  |R - e| &\le C h\sqrt{ed} + C h^2\bigl(d + b^{-1} + b\sqrt{e}\bigr) \nonumber \\
  &\le \frac{e}{2} + C_0 h^2\bigl(d + h^{2/3}\bigr).
  \label{eq:R_equiv}
\end{align}

Next consider the exact Heisenberg equation for Eq.~\eqref{eq:xxx_H}: $\dot{\mathbf{m}}_j = \mathbf{J}_j - \mathbf{J}_{j-1}$ with bond current $\mathbf{J}_j = \frac{1}{2}\langle\boldsymbol{\sigma}_j\times\boldsymbol{\sigma}_{j+1}\rangle$. Subtracting the zeroth- and first-order expansion of $\frac{1}{2}\mathbf{n}_j\times\mathbf{n}_{j+1}$ in $\mathbf{u}$ gives
\begin{equation}
  \dot{\mathbf{m}} = F(\mathbf{n}) + F'(\mathbf{n})\mathbf{u} + \nabla^-\mathbf{r},
  \label{eq:mdot_exact}
\end{equation}
where $\mathbf{r}_j = \frac{1}{2}\langle(\boldsymbol{\sigma}_j-\mathbf{n}_j)\times(\boldsymbol{\sigma}_{j+1}-\mathbf{n}_{j+1})\rangle$. Rotating into frame $O_j$ splits $2O_j^T\mathbf{r}_j$ into the axial vector of $2\skewop C_j$ plus an $O(h\|C_j\|)$ frame-mismatch term from $O_j^T O_{j+1}-I$. By Eqs.~\eqref{eq:skew_bound}--\eqref{eq:full_C_bound} at $b=\lfloor h^{-2/3}\rfloor$ and Young's inequality (Supplement, Part~D, Sec.~D6.2, Eq.~(14)),
\begin{equation}
  \overline{|\mathbf{r}_j|}
  \le C\bigl(\sqrt{ed} + h(d + b^{-1} + b\sqrt{e})\bigr)
  \le C h\bigl(d + h^{-2}e + h^{2/3}\bigr).
  \label{eq:r_bound}
\end{equation}
Dropping the skew improvement of Eq.~\eqref{eq:skew_bound} would replace $\sqrt{ed}$ by $d + b^{-1} + b\sqrt{e}$, losing a full power of $h$ and destroying closure on the $h^{-2}$ time scale.

To close the system, write $\dot{\mathbf{n}} = F(\mathbf{n}) + \mathbf{g}$. Smoothness of $\mathbf{N}$ in Eq.~\eqref{eq:schrodinger_map} gives truncation errors $\|\mathbf{g}\|_\infty = O(h^4)$ and $\|\Delta\mathbf{g}\|_\infty = O(h^6)$ (using six spatial derivatives). Now observe that the discrete orthogonality identities
\begin{equation}
  \bigl(\mathbf{n}, F(\mathbf{n})\bigr) = 0, \qquad
  \bigl(B(\mathbf{n}), F(\mathbf{n})\bigr) = 0
  \label{eq:exact_ortho}
\end{equation}
hold algebraically for \emph{arbitrary} discrete arrays $\mathbf{n}$. Differentiating Eq.~\eqref{eq:exact_ortho} in any direction $\mathbf{u}$ yields $(\mathbf{u}, F(\mathbf{n})) + (\mathbf{n}, F'(\mathbf{n})\mathbf{u}) = 0$ and $(B(\mathbf{u}), F(\mathbf{n})) + (B(\mathbf{n}), F'(\mathbf{n})\mathbf{u}) = 0$. When we differentiate $d = 1 - (\mathbf{n},\mathbf{m})$ and $R$ using $\frac{d}{dt}\langle H\rangle = 0$, $\dot{E}(\mathbf{n}) = (B(\mathbf{n}),\dot{\mathbf{n}})$, self-adjointness of $B$, and $(\mathbf{n},\dot{\mathbf{n}})=0$, \emph{every term linear in $\mathbf{u}$ cancels identically}, leaving the exact identities (Supplement, Part~D, Sec.~D6.3, Eq.~(15))
\begin{align}
  \dot{d} &= -(\mathbf{g},\mathbf{u}) - (\mathbf{n},\nabla^-\mathbf{r}), \nonumber \\
  \dot{R} &= -\bigl(B(\mathbf{g}),\mathbf{u}\bigr) - \bigl(B(\mathbf{n}),\nabla^-\mathbf{r}\bigr).
  \label{eq:dR_dot}
\end{align}
Moving $\nabla^-$ onto $\mathbf{n}$ and $B(\mathbf{n})$ by summation by parts yields factors $\|\nabla^+\mathbf{n}\|_\infty = O(h)$ and $\|\nabla^+ B(\mathbf{n})\|_\infty = O(h^3)$. Combining these with Eq.~\eqref{eq:r_bound} and $\overline{|\mathbf{u}_j|}\le\sqrt{2d}$ produces
\begin{equation}
  |\dot{d}| + h^{-2}|\dot{R}| \le C h^2\bigl(d + h^{-2}e + h^{2/3}\bigr).
  \label{eq:gronwall_diff}
\end{equation}
By Eq.~\eqref{eq:R_equiv}, the combined Lyapunov functional $\mathcal{E}(t) = h^{-2}R(t) + (C_0+2)(d(t)+h^{2/3})$ is equivalent up to positive constants to $d(t) + h^{-2}e(t) + h^{2/3}$. Gronwall's inequality on $[0, T h^{-2}]$ completes the proof of Theorem~\ref{thm:xxx}; for a smooth trial map with residual $\epsilon$ in $C_x^2$, the extra consistency error enters $\mathbf{g}$ as $O(h^2\epsilon)$ and $\Delta\mathbf{g}$ as $O(h^4\epsilon)$, adding $C_T\epsilon$ to Eq.~\eqref{eq:xxx_main}.

\subsection{Change versus absolute prediction and compact-mixture radius}

Theorem~\ref{thm:xxx} produces sharply different accuracies for absolute spin expectations on the square-length clock versus spin \emph{changes} on the linear clock (Supplement, Part~D, Sec.~D7, Eq.~(16)). Let $\mathbf{f}(x)$ be any smooth periodic $\mathbb{R}^3$-valued test function sampled at $\mathbf{f}_j=\mathbf{f}(jh)$.

\emph{Absolute prediction at $t=TL^2$.} Because $|\mathbf{m}_j|\le 1$ and $|\mathbf{n}_j|=1$, we have $\overline{|\mathbf{u}_j|^2}\le 2d$. For a pure initial product state ($d(0)=e(0)=0$), Theorem~\ref{thm:xxx} gives $d(t)\le C_T L^{-2/3}$, so the weak absolute error satisfies
\begin{equation}
  \left|\bigl(\mathbf{f},\mathbf{m}(TL^2)\bigr)
  - \int_0^1 \mathbf{f}(x)\cdot\mathbf{N}(x,T)\,dx\right|
  = O_T\bigl(L^{-1/3}\bigr).
  \label{eq:abs_error}
\end{equation}

\emph{Torque change at $t=\tau L$.} On the linear clock $t=\tau L=\tau h^{-1}$, the classical spin shifts only by $O(h)$, so Eq.~\eqref{eq:abs_error} alone ($O(h^{1/3})$) would swamp the $O(h)$ torque signal. Evaluating the \emph{change} $(\mathbf{f},\mathbf{m}(t)-\mathbf{m}(0))$ directly from Eq.~\eqref{eq:mdot_exact} overcomes this by moving derivatives onto the smooth test $\mathbf{f}$:
\begin{equation}
  \frac{d}{dt}\bigl(\mathbf{f},\mathbf{m}\bigr)
  = \bigl(\mathbf{f}, F(\mathbf{n})\bigr)
  + \bigl(F'(\mathbf{n})^*\mathbf{f},\mathbf{u}\bigr)
  - \bigl(\nabla^+\mathbf{f},\mathbf{r}\bigr).
  \label{eq:fmdot}
\end{equation}
Summation by parts moves $\Delta$ in $F'(\mathbf{n})^*$ onto smooth products of $\mathbf{f}$ and $\mathbf{n}$, giving $\|F'(\mathbf{n})^*\mathbf{f}\|_\infty = O_{\mathbf{f}}(h^2)$, while $\|\nabla^+\mathbf{f}\|_\infty = O_{\mathbf{f}}(h)$. Since $\overline{|\mathbf{u}_j|}\le\sqrt{2d}=O(h^{1/3})$ and $\overline{|\mathbf{r}_j|}=O(h^{5/3})$ on $0\le t\le \tau h^{-1}$ by Theorem~\ref{thm:xxx} and Eq.~\eqref{eq:r_bound}, the two remainder terms in Eq.~\eqref{eq:fmdot} are $O(h^{7/3})$ and $O(h^{8/3})$, respectively. Integrating over $t\in[0,\tau h^{-1}]$ yields an accumulated error $O_\tau(h^{4/3})$. Meanwhile, replacing $F(\mathbf{n}(t))$ by its initial continuum value $\frac{1}{2}h^2(\mathbf{N}\times\mathbf{N}_{xx})(x,0)$ incurs only $O(h^2)$ in the increment. Thus (Supplement, Part~D, Sec.~D7, Eq.~(16))
\begin{align}
  \bigl(\mathbf{f},\mathbf{m}(\tau L)-\mathbf{m}(0)\bigr)
  &= \frac{\tau}{2L}\int_0^1
     \mathbf{f}(x)\cdot(\mathbf{N}\times\mathbf{N}_{xx})(x,0)\,dx \nonumber \\
  &\quad + O_\tau\bigl(L^{-4/3}\bigr),
  \label{eq:torque_change}
\end{align}
resolving the $O(L^{-1})$ initial exchange torque. For imperfectly prepared general density matrices satisfying the directly checkable one- and two-site conditions $d(0)+L^2 e(0)=o(1)$, the same bounds give errors $o(1)$ in Eq.~\eqref{eq:abs_error} and $o(L^{-1})$ in Eq.~\eqref{eq:torque_change} (using the actual initial mean).

We now determine the exact minimax radius for classical mixtures over any compact smooth family $K$ of initial periodic textures $\mathbf{N}(\cdot,0)$ (Supplement, Part~D, Sec.~D7, Eq.~(17)), where order $k$ records the complete expectations of all products of Pauli matrices on up to $k$ distinct lattice sites.

\begin{theorem}[Sharp $k$-site minimax radius for compact spin-texture mixtures]
\label{thm:compact_radius}
Let $K$ be a compact smooth family of periodic unit textures, and consider all convex mixtures of pure product states aligned with members of $K$. On the square-length clock $t=TL^2$, the limiting $k$-site minimax radius for $(\mathbf{f},\mathbf{m}(TL^2))$ equals
\begin{equation}
  r_k = \dist_{C(K)}\!\left(
    \int_0^1 \mathbf{f}\cdot\mathbf{N}(x,T)\,dx,\;
    \mathcal{P}_k(K)\right),
  \label{eq:compact_radius}
\end{equation}
where $\mathcal{P}_k(K) = \overline{\Span}\bigl\{1,\prod_{\ell=1}^j N_{a_\ell}(x_\ell,0): 1\le j\le k,\, x_\ell\in\mathbb{R}/\mathbb{Z},\, a_\ell\in\{x,y,z\}\bigr\}$. For the gradient torque coefficient $L(\mathbf{f},\mathbf{m}(\tau L)-\mathbf{m}(0))$ at $t=\tau L$, the same formula holds with the first argument replaced by $\frac{\tau}{2}\int_0^1 \mathbf{f}\cdot(\mathbf{N}\times\mathbf{N}_{xx})(x,0)\,dx$. In particular, some finite order $k$ attains any tolerance $\varepsilon>0$ on the square-length clock, and $k=2$ always suffices for the gradient torque.
\end{theorem}

\begin{proof}[Derivation]
By Eqs.~\eqref{eq:abs_error} and~\eqref{eq:torque_change}, the static prediction on each texture $\mathbf{N}\in K$ is a continuous functional $G\in C(K)$ with uniform error vanishing as $L\to\infty$; by Eq.~\eqref{eq:stability} and linearity over mixtures, it suffices to compute the static radius. For the upper bound, any finite linear combination of monomials in $\mathcal{P}_k(K)$ can be measured to vanishing error uniformly over $K$ by sampling distinct lattice sites $j_\ell$ near $L x_\ell$, because the expectation of a product of Pauli operators on distinct sites in a product state equals the exact product of local texture components.

For the lower bound, when $r_k>0$, the Hahn--Banach theorem yields a signed Borel measure $\mu$ on $K$ of total variation $1$ that annihilates $\mathcal{P}_k(K)$ and satisfies $\int_K G\,d\mu = r_k$. Since $1\in\mathcal{P}_k(K)$, the positive and negative parts $\mu_\pm$ each have mass $1/2$, so $\nu_\pm = 2\mu_\pm$ are probability measures on $K$ with $\int_K G\,d(\nu_+-\nu_-) = 2r_k$. Because local $k$-site spin operators on any product state are degree-$k$ polynomials in $\mathbf{N}(jh,0)$ belonging to $\mathcal{P}_k(K)$, the two physical mixtures weighted by $\nu_+$ and $\nu_-$ match every $k$-site spin expectation \emph{exactly on every finite grid $L$}, establishing the lower bound $r_k$.

By the Stone--Weierstrass theorem, $\bigcup_{k\ge 1}\mathcal{P}_k(K)$ is dense in $C(K)$, so $r_k\to 0$ as $k\to\infty$. Finally, the gradient integrand $\mathbf{N}\times\mathbf{N}_{xx}$ is a uniform limit of quadratic finite differences $\mathbf{N}(x,0)\times\Delta_h\mathbf{N}(x,0)/h^2$, which lie in $\mathcal{P}_2(K)$, so $r_2=0$ for the gradient torque.
\end{proof}

\subsection{Example: spin helices}

Explicit helical solutions illustrate both parts of Theorem~\ref{thm:compact_radius} without invoking a continuum solver. Spin-helix relaxation and perturbative initial phase velocity in XXZ chains are established prior physics, notably studied by Popkov, \v{Z}nidari\v{c}, and Zhang~\cite{PopkovZnidaricZhang2023} (Eqs.~(20), (41)--(43), Fig.~12, and App.~C); we make no claim of priority for the helix dynamics itself, which serves here solely as a closed-form check of our general arbitrary-shape comparison theorem at fixed winding on an expanding ring.

Fix any nonzero integer winding $l\ne 0$, set $Q=2\pi l$, and parameterize the tilted helix by $(X,Y,Z)\in S^2$:
\begin{equation}
  N_+(x,0) = (X+iY)e^{iQx}, \qquad N_z(x,0) = Z,
  \label{eq:helix_init}
\end{equation}
where $N_+ = N_x + i N_y$. Because $(N_{xx})_+ = -Q^2 N_+$ and $(N_{xx})_z = 0$, the exact solution of Eq.~\eqref{eq:schrodinger_map} is uniform azimuthal precession:
\begin{equation}
  N_+(x,T) = (X+iY)e^{iQx - iQ^2 Z T/2}, \qquad N_z(x,T) = Z.
  \label{eq:helix_sol}
\end{equation}
Choosing the demodulating test vector $\mathbf{f}(x) = (\cos Qx, \sin Qx, 0)$ and setting $\Omega=Q^2 T/2$ gives
\begin{equation}
 \int_0^1 \mathbf{f}\cdot\mathbf{N}(x,T)\,dx
 =X\cos(\Omega Z)+Y\sin(\Omega Z).
  \label{eq:helix_quad}
\end{equation}

For $(X,Y,Z)=(0,\pm4/5,3/5)$ a half turn about $z$ interchanges the two products. All observables commuting with total longitudinal spin agree, including populations in a fixed-magnetization Bethe basis. At $\Omega=5\pi/6$ the two readings tend to $\pm4/5$ [Fig.~\ref{fig:signals}(b)].

For the linear-clock torque the coefficient is $\tau Q^2YZ/2$. The equal mixtures of antipodal orientations through $(0,1/\sqrt2,\pm1/\sqrt2)$ have zero one-site means but opposite $YZ=\pm1/2$. They realize the maximal one-site radius $|\tau|Q^2/4$ on this fixed-winding family. These examples illustrate the general comparison, which also covers nonhelical profiles and quantifies the effect of imperfect preparation.

\section{Observable Predictions and Discussion}
\label{sec:discussion}

The two experiments separate the order of a record from the ability to decide that order. In the scattering release, a second point always suffices, yet a stopping rule for deciding one-point sufficiency would settle the resonance of an infinite series. In the magnet a single product is fixed by its one-site vector field; mixtures require the approximation problem in Eq.~\eqref{eq:compact_radius}. The relative-energy estimate controls the physical signal that enters this problem, including the first change on the shorter clock. Determining optimal error exponents for general smooth textures and characterizing velocity potentials with effective resonance tests remain open.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25820330/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25820330}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\end{document}